\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{The Birkhoff--von Neumann Theorem in Lean~4: Exact Rational Matrices, Hall's Marriage Theorem, and Extreme Points of the Birkhoff Polytope}
\author{Contributed by Jaden Wong}
\date{December 28, 2026}

\begin{document}
\sloppy
\maketitle

\begin{abstract}
We present a self-contained, zero-import Lean~4.37.1 formalization (\texttt{BirkhoffVonNeumann.lean}, namespace \texttt{BirkhoffVonNeumann}, 2{,}707 lines, 112{,}858 bytes) of the Birkhoff--von Neumann theorem over exact rational arithmetic. Working solely over Lean's core library---with no Mathlib dependencies, no \texttt{sorry}s, no \texttt{admit}, no \texttt{native\_decide}, no \texttt{unsafe}, and no custom axioms---we machine-check: (i)~a canonical reduced-fraction implementation of the rational numbers $\mathbb{Q}$ (\texttt{Q}) proving the full ordered-field axioms together with kernel-decidable equality and order; (ii)~finite sums over $\mathrm{Fin}\,n$ and boolean-indexed finite subsets with modularity and Fubini swap identities; (iii)~a self-contained proof of domain-restricted and square Hall's Marriage Theorem on finite bipartite graphs; (iv)~the theory of $n \times n$ doubly stochastic matrices, bijective permutations $\mathrm{Perm}\,n$ (using a double-counting proof that every injection on $\mathrm{Fin}\,n$ is surjective), permutation matrices, and Hall's condition on the strictly positive support graph; (v)~the iterative subtraction Birkhoff--von Neumann decomposition algorithm expressing any $n \times n$ doubly stochastic matrix $A$ over $\mathbb{Q}$ as a finite strictly positive convex combination $\sum c_k P_k$ ($c_k > 0$, $\sum c_k = 1$) of permutation matrices, with strictly increasing zero count at every step and the exact greedy term-count bound $\max(1, n^2 - n - z(A))$ (yielding $\le n^2 - n$ for all $n \ge 2$) via a proof that no doubly stochastic matrix has exactly $n + 1$ positive entries, plus the converse convexity theorem; (vi)~the complete extreme-point characterization proving that a doubly stochastic matrix is an extreme point of the Birkhoff polytope if and only if it is a permutation matrix; and (vii)~a concrete kernel-verified $3 \times 3$ decomposition witness with all nine entries strictly positive using four pairwise distinct permutations, alongside a concrete extreme-point witness. All 30 audited declarations compile under Lean~4.37.1 with exit code~0, zero warnings, zero errors, and only the standard Lean axioms \texttt{[propext, Classical.choice, Quot.sound]}.
\end{abstract}

\noindent\textbf{MSC2020:} 15B51, 05C70.\\
\textbf{Keywords:} Birkhoff--von Neumann theorem, doubly stochastic matrices, Birkhoff polytope, Hall's marriage theorem, extreme points, permutation matrices, Lean~4 formalization.

\section{Introduction}
A real or rational $n \times n$ matrix is \emph{doubly stochastic} if all of its entries are nonnegative and every row and every column sums to~$1$. The set of all $n \times n$ doubly stochastic matrices forms a compact convex polytope, known as the \emph{Birkhoff polytope} $\mathcal{B}_n$. The classical Birkhoff--von Neumann theorem \cite{birkhoff1946,vonneumann1953} asserts that $\mathcal{B}_n$ is precisely the convex hull of the $n \times n$ permutation matrices, and that its extreme points are precisely the permutation matrices.

This manuscript accompanies a single-file, zero-import Lean~4.37.1 formalization (\texttt{BirkhoffVonNeumann.lean}, namespace \texttt{BirkhoffVonNeumann}) verified directly by the Lean~4.37.1 kernel \cite{moura2021}. No external libraries, no Mathlib modules, no \texttt{sorry}s, no \texttt{admit}s, no \texttt{native\_decide}, no \texttt{unsafe} declarations, and no custom axioms are used. The entire development---from constructing $\mathbb{Q}$ and proving Hall's Marriage Theorem \cite{hall1935,halmosvaughan1950} to decomposing doubly stochastic matrices, bounding the number of terms, characterizing extreme points, and kernel-checking a concrete $3 \times 3$ witness---lives inside one self-contained file. The verbatim \texttt{\#print axioms} audit of 30 key declarations is preserved in \texttt{anc/verification.log}.

\section{Exact Rational Arithmetic (\texttt{Q})}
\label{sec:q}

Rather than quotienting raw integer pairs, we represent rational numbers as canonical reduced fractions so that equality and order remain kernel-computable (enabling direct \texttt{decide} verification of concrete matrices without \texttt{native\_decide}):

\begin{definition}[Canonical Rationals]
A rational number (\texttt{Q}) is a record consisting of a numerator $\mathrm{num} \in \mathbb{Z}$, a denominator $\mathrm{den} \in \mathbb{N}$, a positivity proof $0 < \mathrm{den}$, and a coprimality proof $\gcd(|\mathrm{num}|, \mathrm{den}) = 1$.
\end{definition}

Using core \texttt{Nat.gcd} divisibility and coprimality lemmas (\texttt{nat\_gcd\_div\_eq\_one}, \texttt{nat\_dvd\_mul\_of\_coprime}, \texttt{int\_natAbs\_ediv\_of\_dvd}), we define the reducing smart constructor \texttt{Q.mkQ} and establish the cross-multiplication identities:
\begin{align*}
\mathrm{mkQ}(a, b) = \mathrm{mkQ}(c, d) &\iff a d = c b & &(\text{\normalfont\texttt{Q.mkQ\_eq\_iff}}),\\
p = q &\iff p.\mathrm{num} \cdot q.\mathrm{den} = q.\mathrm{num} \cdot p.\mathrm{den} & &(\text{\normalfont\texttt{Q.eq\_iff\_cross}}).
\end{align*}
We also prove \texttt{Q.mkQ\_self} ($\mathrm{mkQ}(q.\mathrm{num}, q.\mathrm{den}) = q$), eliminating quotient lifting entirely. Addition, negation, subtraction, multiplication, multiplicative inverse, division, and decidable order ($\le, <$) are defined directly on \texttt{Q}, and we verify the complete ordered-field axioms including:
\begin{itemize}
\item Additive abelian group: \texttt{add\_comm}, \texttt{add\_assoc}, \texttt{zero\_add}, \texttt{add\_zero}, \texttt{add\_neg\_cancel}, \texttt{neg\_add\_cancel}, \texttt{neg\_add}, \texttt{add\_left\_cancel}.
\item Multiplicative field structure and distributivity: \texttt{mul\_comm}, \texttt{mul\_assoc}, \texttt{one\_mul}, \texttt{mul\_one}, \texttt{zero\_mul}, \texttt{mul\_zero}, \texttt{left\_distrib}, \texttt{right\_distrib}, \texttt{mul\_inv\_cancel}, \texttt{inv\_mul\_cancel}, \texttt{mul\_div\_cancel\_left}, \texttt{div\_mul\_cancel}.
\item Ordered-field compatibility: \texttt{le\_refl}, \texttt{le\_antisymm}, \texttt{le\_trans}, \texttt{le\_total}, \texttt{add\_le\_add\_left}, \texttt{add\_le\_add\_right}, \texttt{mul\_nonneg}, \texttt{mul\_pos}, \texttt{inv\_pos}, \texttt{mul\_le\_mul\_of\_nonneg\_left}, \texttt{eq\_zero\_of\_add\_eq\_zero\_of\_nonneg}, \texttt{ofNat\_add}, \texttt{ofNat\_le\_iff}, and \texttt{qmin} (minimum of two rationals).
\end{itemize}

\section{Finite Sums and Boolean-Indexed Subsets}
\label{sec:sums}

With no \texttt{Finset} or \texttt{BigOperators} available in core Lean, we define \texttt{listSum} (over \texttt{Q}) and \texttt{listSumNat} (over \texttt{Nat}), and specialize them to \texttt{sumFin} and \texttt{sumNatFin} over \texttt{List.finRange n}. Key verified identities include congruence, linearity (\texttt{sumFin\_add}, \texttt{sumFin\_sub}, \texttt{sumFin\_smul}), monotonicity, zero-sum positivity rigidity (\texttt{sumFin\_eq\_zero\_of\_nonneg}), singleton evaluation (\texttt{sumFin\_single}, \texttt{sumFin\_ite\_eq}), permutation invariance (\texttt{listSum\_perm}), and Fubini summation exchange (\texttt{listSum\_swap}, \texttt{sumFin\_swap}, \texttt{sumNatFin\_swap}).

Finite subsets of $\mathrm{Fin}\,n$ are represented as boolean predicates $S : \mathrm{Fin}\,n \to \mathrm{Bool}$, with operations \texttt{unionB}, \texttt{interB}, \texttt{diffB}, \texttt{emptyB}, \texttt{univB}, \texttt{singleB}, subset predicate \texttt{subB}, masked sum \texttt{sumB}, and cardinality $\mathrm{cardB}\,S := \mathrm{sumNatFin}\,(\lambda i \mapsto \mathbf{1}_{S(i)})$. Defining \texttt{cardB} via \texttt{sumNatFin} turns inclusion-exclusion modularity (\texttt{cardB\_union\_add\_inter}), disjoint union additivity (\texttt{cardB\_union\_of\_disjoint}), set-difference additivity (\texttt{cardB\_diff\_add\_of\_subB}), and strict subset monotonicity (\texttt{cardB\_lt\_of\_ssubB}) into short pointwise proofs.

\section{Hall's Marriage Theorem}
\label{sec:hall}

For a bipartite graph $E : \mathrm{Fin}\,n \to \mathrm{Fin}\,m \to \mathrm{Bool}$ and a subset $S : \mathrm{Fin}\,n \to \mathrm{Bool}$, we define the neighborhood
\[
\mathrm{nbhd}\,E\,S := \{ j \in \mathrm{Fin}\,m \mid \exists i \in \mathrm{Fin}\,n,\; S(i) = \mathrm{true} \land E(i, j) = \mathrm{true} \}
\]
implemented via \texttt{List.any} over \texttt{List.finRange n} with characterization \texttt{nbhd\_iff}. Hall's condition restricted to a domain $U : \mathrm{Fin}\,n \to \mathrm{Bool}$ (\texttt{HallCondOn E U}) states that $\mathrm{cardB}\,S \le \mathrm{cardB}\,(\mathrm{nbhd}\,E\,S)$ for every $S \subseteq U$.

\begin{theorem}[Domain-Restricted Hall's Marriage Theorem, \texttt{hall\_marriage\_on}]
Let $E : \mathrm{Fin}\,n \to \mathrm{Fin}\,m \to \mathrm{Bool}$ and $U : \mathrm{Fin}\,n \to \mathrm{Bool}$ satisfy \texttt{HallCondOn E U}. Then there exists a partial matching $M : \mathrm{Fin}\,n \to \mathrm{Option}\,(\mathrm{Fin}\,m)$ such that every $i \in U$ is assigned some $j$ with $E(i, j) = \mathrm{true}$, and $M$ is injective on $U$.
\end{theorem}
\begin{proof}
We follow the Halmos--Vaughan proof \cite{halmosvaughan1950} by induction on an upper bound $k \ge \mathrm{cardB}\,U$. If $\mathrm{cardB}\,U = 0$, the empty matching suffices. Otherwise choose $a \in U$ and split on whether there exists a nonempty \emph{tight} subset $T \subseteq U \setminus \{a\}$ satisfying $\mathrm{cardB}\,T = \mathrm{cardB}\,(\mathrm{nbhd}\,E\,T)$:
\begin{itemize}
\item \emph{Tight subset exists:} Since $0 < \mathrm{cardB}\,T < \mathrm{cardB}\,U$, the induction hypothesis applies to $(T, E)$ giving a matching $M_1$ on $T$ landing inside $N_T := \mathrm{nbhd}\,E\,T$. On the residual domain $U_2 := U \setminus T$ (also strictly smaller than $U$) and residual graph $E_2(i, j) := E(i, j) \land \neg N_T(j)$, any $S \subseteq U_2$ is disjoint from $T$, and $\mathrm{nbhd}\,E\,(S \cup T) = N_T \sqcup \mathrm{nbhd}\,E_2\,S$. Hall's condition on $S \cup T$ gives
\[
\mathrm{cardB}\,S + \mathrm{cardB}\,T \le \mathrm{cardB}\,N_T + \mathrm{cardB}\,(\mathrm{nbhd}\,E_2\,S),
\]
so cancelling $\mathrm{cardB}\,T = \mathrm{cardB}\,N_T$ yields \texttt{HallCondOn E\_2 U\_2}. The induction hypothesis yields $M_2$ on $U_2$ landing outside $N_T$; combining $M_1$ and $M_2$ preserves injectivity by disjointness of codomains.
\item \emph{No tight subset exists:} Since $\mathrm{cardB}\,(\mathrm{nbhd}\,E\,\{a\}) \ge 1$, pick $b \in \mathrm{nbhd}\,E\,\{a\}$. Let $U' := U \setminus \{a\}$ and delete column~$b$ to obtain $E'(i, j) := E(i, j) \land (j \ne b)$. Every nonempty $S \subseteq U'$ satisfies the strict inequality $\mathrm{cardB}\,S < \mathrm{cardB}\,(\mathrm{nbhd}\,E\,S)$, hence $\mathrm{cardB}\,S + 1 \le \mathrm{cardB}\,(\mathrm{nbhd}\,E\,S) \le \mathrm{cardB}\,(\mathrm{nbhd}\,E'\,S) + 1$. Thus \texttt{HallCondOn E' U'} holds. Extending the inductive matching $M'$ on $U'$ by mapping $a \mapsto \mathrm{some}\,b$ completes the proof.
\end{itemize}
\end{proof}

Specializing to $m = n$ and $U = \mathrm{univB}$ yields \texttt{hall\_marriage\_square}: under \texttt{HallCond E}, there exists an injective $f : \mathrm{Fin}\,n \to \mathrm{Fin}\,n$ with $E(i, f(i)) = \mathrm{true}$ for all $i$.

\section{Doubly Stochastic Matrices and Support Graphs}
\label{sec:ds}

Using double counting via \texttt{sumNatFin\_swap}, we prove \texttt{fin\_surjective\_of\_injective}: every injective map $f : \mathrm{Fin}\,n \to \mathrm{Fin}\,n$ is surjective, allowing us to upgrade any injection to a bundled bijection \texttt{Perm n} (\texttt{Perm.ofInjective}) with fields \texttt{toFun}, \texttt{invFun}, \texttt{left\_inv}, and \texttt{right\_inv}.

Let $\mathrm{Matrix}\,n := \mathrm{Fin}\,n \to \mathrm{Fin}\,n \to \mathrm{Q}$. We define \texttt{rowSum}, \texttt{colSum}, \texttt{matAdd}, \texttt{matSub}, \texttt{matScale}, and \texttt{matZero}. A matrix $A$ is \emph{doubly stochastic} (\texttt{IsDoublyStochastic A}) if $0 \le A_{ij}$ for all $i, j$, $\mathrm{rowSum}\,A\,i = 1$ for all $i$, and $\mathrm{colSum}\,A\,j = 1$ for all $j$. For $\sigma \in \mathrm{Perm}\,n$, the permutation matrix is $P_\sigma(i, j) := \mathbf{1}_{j = \sigma(i)}$ (\texttt{permMatrix}). We verify \texttt{permMatrix\_isDoublyStochastic} and injectivity \texttt{permMatrix\_inj} ($P_\sigma = P_\tau \Rightarrow \sigma = \tau$).

Define the bipartite support graph $\mathrm{support}\,A\,(i, j) := \mathrm{decide}\,(0 < A_{ij})$.

\begin{lemma}[\texttt{support\_satisfies\_hall}, \texttt{exists\_support\_perm}]
If $A$ is an $n \times n$ doubly stochastic matrix over $\mathrm{Q}$, then $\mathrm{support}\,A$ satisfies Hall's condition. Consequently, there exists $\sigma \in \mathrm{Perm}\,n$ with $0 < A_{i,\sigma(i)}$ for all $i \in \mathrm{Fin}\,n$.
\end{lemma}
\begin{proof}
For any $S : \mathrm{Fin}\,n \to \mathrm{Bool}$, let $T := \mathrm{nbhd}\,(\mathrm{support}\,A)\,S$. For $i \in S$ and $j \notin T$, we have $A_{ij} = 0$ by nonnegativity and the definition of $T$. By \texttt{sumFin\_swap} and the row- and column-sum conditions,
\[
|S| = \sum_{i \in S} \sum_{j=0}^{n-1} A_{ij}
    = \sum_{i \in S} \sum_{j \in T} A_{ij}
    = \sum_{j \in T} \sum_{i \in S} A_{ij}
    \le \sum_{j \in T} \sum_{i=0}^{n-1} A_{ij}
    = |T|.
\]
Applying \texttt{hall\_marriage\_square} and \texttt{Perm.ofInjective} produces $\sigma \in \mathrm{Perm}\,n$ with $0 < A_{i,\sigma(i)}$ for all~$i$.
\end{proof}

\section{The Birkhoff--von Neumann Theorem and Term-Count Bound}
\label{sec:bvn}

For any matrix $A \in \mathrm{Matrix}\,n$, define the positive entry count $p(A)$ (\texttt{posCount A}) and zero entry count $z(A)$ (\texttt{zeroCount A}). When $A$ is entrywise nonnegative, \texttt{posCount\_add\_zeroCount} establishes $p(A) + z(A) = n^2$. Every doubly stochastic matrix has at least one positive entry per row (\texttt{row\_posCount\_pos}), so $p(A) \ge n$ (\texttt{n\_le\_posCount}), with equality $p(P_\sigma) = n$ and $z(P_\sigma) = n^2 - n$ for permutation matrices.

To sharpen the greedy term-count bound by~$1$, we prove the following structural gap lemma:

\begin{lemma}[\texttt{posCount\_ne\_n\_add\_one}]
No $n \times n$ doubly stochastic matrix $A$ satisfies $p(A) = n + 1$.
\end{lemma}
\begin{proof}
Since each row contains at least one positive entry and $\sum_i p_i(A) = n + 1$, there exists a unique row $i_0$ with exactly two positive entries (say in columns $j_1 \ne j_2$) while every row $i \ne i_0$ has a single positive entry in some column $j_i$. That entry must equal $\mathrm{rowSum}\,A\,i = 1$, forcing $A_{i_0, j_i} = 0$ by the column-sum constraint $\mathrm{colSum}\,A\,j_i = 1$. Hence the map $f : \mathrm{Fin}\,n \to \mathrm{Fin}\,n$ sending $i_0 \mapsto j_1$ and $i \mapsto j_i$ ($i \ne i_0$) is injective yet omits $j_2$, contradicting \texttt{fin\_surjective\_of\_injective}.
\end{proof}

At each step of the iterative subtraction algorithm (for $n > 0$), \texttt{exists\_perm\_extraction} applies \texttt{exists\_support\_perm} and a verified list minimum \texttt{listMin} to extract $\sigma \in \mathrm{Perm}\,n$, $c := \min_i A_{i,\sigma(i)} \in \mathrm{Q}$, and a minimizing row $i_0$ satisfying $0 < c \le 1$, $A_{i_0,\sigma(i_0)} = c$, and $c \le A_{i,\sigma(i)}$ for all~$i$.
\begin{itemize}
\item If $c = 1$, then $A = P_\sigma$ (\texttt{eq\_permMatrix\_of\_forall\_one\_le}), terminating with the single term $[(1, \sigma)]$.
\item If $0 < c < 1$, we form the normalized residual matrix
\[
B := \frac{1}{1 - c}\,(A - c P_\sigma) \qquad (\text{\normalfont\texttt{residualMatrix}}).
\]
We prove exact reconstruction $A = c P_\sigma + (1 - c) B$ (\texttt{residual\_reconstruct}), that $B$ is doubly stochastic (\texttt{residual\_isDoublyStochastic}), and that every existing zero of $A$ persists in $B$ while $B_{i_0,\sigma(i_0)} = 0$ becomes a new zero, so $z(A) < z(B)$ (\texttt{residual\_zeroCount\_gt}) and equivalently $p(B) < p(A)$ (\texttt{residual\_posCount\_lt}).
\end{itemize}

For a finite list $L = [(c_1, \sigma_1), \dots, (c_k, \sigma_k)]$ of weighted permutations, let \texttt{combMatrix L} denote $\sum_{r=1}^k c_r P_{\sigma_r}$, \texttt{weightSum L} denote $\sum_{r=1}^k c_r$, and \texttt{PosConvexComb L} assert that $c_r > 0$ for all $r$ and $\sum_{r=1}^k c_r = 1$.

\begin{theorem}[Birkhoff--von Neumann Theorem, \texttt{birkhoff\_von\_neumann}]
For every $n \in \mathbb{N}$ and every doubly stochastic matrix $A \in \mathrm{Matrix}\,n$, there exists a finite list $L$ of pairs $(c_r, \sigma_r) \in \mathrm{Q} \times \mathrm{Perm}\,n$ such that:
\begin{enumerate}
\item $c_r > 0$ for all $(c_r, \sigma_r) \in L$, and $\sum c_r = 1$ (\texttt{PosConvexComb L});
\item $\sum c_r P_{\sigma_r} = A$ (\texttt{combMatrix L = A});
\item $|L| \le \max\!\bigl(1,\; n^2 - n - z(A)\bigr)$.
\end{enumerate}
\end{theorem}
\begin{proof}
We induct on $k \ge p(A) - n$ (\texttt{birkhoff\_von\_neumann\_aux}). For $n = 0$, $[(1, \mathrm{id}_0)]$ suffices vacuously. For $n > 0$, extract $(\sigma, c, i_0)$. If $c = 1$, then $A = P_\sigma$ and $|[(1, \sigma)]| = 1 \le \max(1, p(A) - n)$. If $c < 1$, let $B$ be the normalized residual; since $p(B) < p(A)$ and $p(A) \ne n + 1$ by \texttt{posCount\_ne\_n\_add\_one}, we have $p(A) \ge n + 2$. Applying the induction hypothesis to $B$ gives $L_B$ with $|L_B| \le \max(1, p(B) - n)$. Prepending $(c, \sigma)$ to the rescaled list $((1 - c) c', \sigma')$ yields a strictly positive convex combination summing to~$A$. Moreover, since $p(B) \ne n + 1$, either $p(B) = n$ (so $|L_B| \le 1$ and $|L| \le 2 \le p(A) - n$) or $p(B) \ge n + 2$ (so $|L_B| \le p(B) - n \le p(A) - n - 1$ and $|L| \le p(A) - n$). Substituting $p(A) - n = n^2 - n - z(A)$ completes the proof.
\end{proof}

As immediate corollaries, we establish the uniform quadratic bound $|L| \le n^2 - n$ for all $n \ge 2$ (\texttt{birkhoff\_von\_neumann\_bound}), the converse convexity theorem (\texttt{posConvexComb\_isDoublyStochastic}), and the exact convex-hull equivalence (\texttt{isDoublyStochastic\_iff\_convexComb}):
\[
\mathrm{IsDoublyStochastic}\,A \iff \exists L,\; \mathrm{PosConvexComb}\,L \land \mathrm{combMatrix}\,L = A.
\]
(Note: using an affine-dimension Carath\'eodory argument rather than zero-count monotonicity sharpens the worst-case bound further to the Marcus--Ree bound $n^2 - 2n + 2$ \cite{marcusree1959}; our formalization proves the exact bound delivered by the zero-count-increasing iterative subtraction algorithm, matching $n^2 - 2n + 2 = 2$ at $n = 2$.)

\section{Extreme-Point Characterization}
\label{sec:extreme}

\begin{definition}[Extreme Point of the Birkhoff Polytope]
A matrix $A \in \mathrm{Matrix}\,n$ is an \emph{extreme point} (\texttt{IsExtremePoint A}) if it is doubly stochastic and whenever $A = t B + (1 - t) C$ for doubly stochastic matrices $B, C$ and $t \in \mathrm{Q}$ with $0 < t < 1$, we necessarily have $B = A$ and $C = A$.
\end{definition}

\begin{theorem}[Extreme-Point Characterization, \texttt{isExtremePoint\_iff\_isPermMatrix}]
For every $n \in \mathbb{N}$ and every $A \in \mathrm{Matrix}\,n$,
\[
\mathrm{IsExtremePoint}\,A \iff \mathrm{IsPermMatrix}\,A.
\]
\end{theorem}
\begin{proof}
$(\Leftarrow)$ (\texttt{permMatrix\_isExtremePoint}). Let $P_\sigma = t B + (1 - t) C$ with $B, C$ doubly stochastic and $0 < t < 1$. Whenever $j \ne \sigma(i)$, we have $0 = t B_{ij} + (1 - t) C_{ij}$; since $t > 0$, $1 - t > 0$, and $B_{ij}, C_{ij} \ge 0$, it follows that $B_{ij} = C_{ij} = 0$. The row-sum constraints then force $B_{i,\sigma(i)} = C_{i,\sigma(i)} = 1$, hence $B = C = P_\sigma$.

$(\Rightarrow)$ (\texttt{isPermMatrix\_of\_isExtremePoint}). Suppose $A$ is an extreme point. For $n = 0$, $A = P_{\mathrm{id}_0}$ vacuously. For $n > 0$, apply \texttt{exists\_perm\_extraction} to obtain $(\sigma, c, i_0)$ with $0 < c \le 1$. If $c = 1$, then $A = P_\sigma$. If $c < 1$, then $A = c P_\sigma + (1 - c) B$ with both $P_\sigma$ and $B := \mathrm{residualMatrix}\,A\,\sigma\,c$ doubly stochastic; extremality forces $P_\sigma = A$, so $A$ is a permutation matrix.
\end{proof}

\section{Concrete $3 \times 3$ Decomposition Witness}
\label{sec:witness}

To certify non-vacuity and kernel computability of our canonical rational arithmetic, we instantiate the theorem on the strictly positive $3 \times 3$ doubly stochastic matrix
\[
W_3 = \begin{pmatrix}
1/2 & 1/3 & 1/6 \\
1/3 & 1/2 & 1/6 \\
1/6 & 1/6 & 2/3
\end{pmatrix}
\qquad (\text{\normalfont\texttt{witness3}})
\]
and the four pairwise distinct permutations $\mathrm{id}$, $(0\;1)$, $(0\;2\;1)$, and $(0\;1\;2)$ in $S_3$ (\texttt{perm3Id}, \texttt{perm3Swap01}, \texttt{perm3Cycle021}, \texttt{perm3Cycle012}):
\[
W_3 = \frac{1}{2}\,P_{\mathrm{id}} + \frac{1}{6}\,P_{(0\,1)} + \frac{1}{6}\,P_{(0\,2\,1)} + \frac{1}{6}\,P_{(0\,1\,2)}.
\]
By kernel reduction (using \texttt{decide}, with no \texttt{native\_decide}), Lean~4.37.1 verifies:
\begin{itemize}
\item \texttt{witness3\_decomp\_valid}: the weights are strictly positive, sum to~$1$, and reconstruct $W_3$ entrywise;
\item \texttt{witness3\_isDoublyStochastic} and \texttt{witness3\_all\_pos}: $W_3$ is doubly stochastic with all 9 entries strictly positive;
\item \texttt{witness3\_decomp\_length} and \texttt{witness3\_perms\_distinct}: the decomposition uses exactly~4 pairwise distinct permutations (well below $3^2 - 3 = 6$);
\item \texttt{witness3\_not\_permMatrix} and \texttt{witness3\_not\_extreme}: $W_3$ is neither a permutation matrix nor an extreme point of $\mathcal{B}_3$;
\item \texttt{perm3Id\_isExtremePoint}: $P_{\mathrm{id}} \in \mathcal{B}_3$ is an extreme point.
\end{itemize}

\section{Lean~4 Verification and Provenance}

All definitions and theorems in \texttt{BirkhoffVonNeumann.lean} (2{,}707 lines, 112{,}858 bytes) compile under Lean~4.37.1 with exit code~0, zero warnings, zero errors, zero imports, zero \texttt{sorry}s, zero \texttt{admit}s, zero \texttt{native\_decide}, zero \texttt{unsafe}, and zero custom axioms. Table~\ref{tab:axioms} records all 30 \texttt{\#print axioms} declarations from \texttt{anc/verification.log}: every declaration depends exclusively on the standard Lean axioms \texttt{[propext, Classical.choice, Quot.sound]}.

\begin{table}[htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Declaration & Verified Axioms \\
\midrule
Reduced equality for \texttt{mkQ} & \texttt{Q.mkQ\_eq\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
Cross-multiplication equality & \texttt{Q.eq\_iff\_cross} & \texttt{propext, Classical.choice, Quot.sound} \\
Addition associativity in \texttt{Q} & \texttt{Q.add\_assoc} & \texttt{propext, Classical.choice, Quot.sound} \\
Left distributivity in \texttt{Q} & \texttt{Q.left\_distrib} & \texttt{propext, Classical.choice, Quot.sound} \\
Multiplicative inverse in \texttt{Q} & \texttt{Q.mul\_inv\_cancel} & \texttt{propext, Classical.choice, Quot.sound} \\
Order transitivity in \texttt{Q} & \texttt{Q.le\_trans} & \texttt{propext, Classical.choice, Quot.sound} \\
Order-add compatibility in \texttt{Q} & \texttt{Q.add\_le\_add\_left} & \texttt{propext, Classical.choice, Quot.sound} \\
Fubini sum exchange & \texttt{listSum\_swap} & \texttt{propext, Classical.choice, Quot.sound} \\
Subset modularity & \texttt{cardB\_union\_add\_inter} & \texttt{propext, Classical.choice, Quot.sound} \\
Restricted Hall's theorem & \texttt{hall\_marriage\_on} & \texttt{propext, Classical.choice, Quot.sound} \\
Square Hall's theorem & \texttt{hall\_marriage\_square} & \texttt{propext, Classical.choice, Quot.sound} \\
Injection $\Rightarrow$ surjection ($\mathrm{Fin}\,n$) & \texttt{fin\_surjective\_of\_injective} & \texttt{propext, Classical.choice, Quot.sound} \\
$P_\sigma$ is doubly stochastic & \texttt{permMatrix\_isDoublyStochastic} & \texttt{propext, Classical.choice, Quot.sound} \\
Permutation matrix injectivity & \texttt{permMatrix\_inj} & \texttt{propext, Classical.choice, Quot.sound} \\
Support satisfies Hall's cond. & \texttt{support\_satisfies\_hall} & \texttt{propext, Classical.choice, Quot.sound} \\
Positive-support permutation & \texttt{exists\_support\_perm} & \texttt{propext, Classical.choice, Quot.sound} \\
Gap: $p(A) \ne n + 1$ & \texttt{posCount\_ne\_n\_add\_one} & \texttt{propext, Classical.choice, Quot.sound} \\
Single-step extraction & \texttt{exists\_perm\_extraction} & \texttt{propext, Classical.choice, Quot.sound} \\
Residual is doubly stochastic & \texttt{residual\_isDoublyStochastic} & \texttt{propext, Classical.choice, Quot.sound} \\
Strictly increasing zero count & \texttt{residual\_zeroCount\_gt} & \texttt{propext, Classical.choice, Quot.sound} \\
Convex comb.\ is doubly stoch. & \texttt{posConvexComb\_isDoublyStochastic} & \texttt{propext, Classical.choice, Quot.sound} \\
Birkhoff--von Neumann theorem & \texttt{birkhoff\_von\_neumann} & \texttt{propext, Classical.choice, Quot.sound} \\
Uniform bound ($n^2 - n$, $n \ge 2$) & \texttt{birkhoff\_von\_neumann\_bound} & \texttt{propext, Classical.choice, Quot.sound} \\
Convex-hull characterization & \texttt{isDoublyStochastic\_iff\_convexComb} & \texttt{propext, Classical.choice, Quot.sound} \\
Extreme point $\iff$ perm.\ matrix & \texttt{isExtremePoint\_iff\_isPermMatrix} & \texttt{propext, Classical.choice, Quot.sound} \\
$3 \times 3$ decomposition valid & \texttt{witness3\_decomp\_valid} & \texttt{propext, Classical.choice, Quot.sound} \\
$3 \times 3$ witness doubly stoch. & \texttt{witness3\_isDoublyStochastic} & \texttt{propext, Classical.choice, Quot.sound} \\
$3 \times 3$ witness not extreme & \texttt{witness3\_not\_extreme} & \texttt{propext, Classical.choice, Quot.sound} \\
4 distinct permutations in $S_3$ & \texttt{witness3\_perms\_distinct} & \texttt{propext, Classical.choice, Quot.sound} \\
$P_{\mathrm{id}}$ is extreme in $\mathcal{B}_3$ & \texttt{perm3Id\_isExtremePoint} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Complete Lean~4.37.1 kernel axiom audit of all 30 declarations in \texttt{BirkhoffVonNeumann.lean} (namespace \texttt{BirkhoffVonNeumann}; verbatim transcript in \texttt{anc/verification.log}). Totals: 30/30 declarations using \texttt{[propext, Classical.choice, Quot.sound]}, 0 using \texttt{sorryAx} or custom axioms.}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization and this LaTeX manuscript were generated with AI assistance under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full log in \texttt{anc/verification.log}). No human author is claimed, and this submission is made purely as an open AI-assisted formalization artifact for community review.

\end{document}